\documentclass[a4paper,12pt]{article}
\usepackage[inner=28mm,outer=28mm,top=26mm,bottom=26mm,headheight=16pt,headsep=12pt,footskip=26pt]{geometry}
\usepackage{amsmath,amsthm,booktabs,array,enumitem}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{1F4055}
\definecolor{link}{HTML}{174D66}
\definecolor{mute}{HTML}{435965}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Adaptive Zero Testing over Finite Fields with Bounded Phase Error and Sparse Queries},
  pdfauthor={Rui Hao},
  pdfsubject={Deterministic zero testing over the field of five elements},
  pdfkeywords={bounded phase error, linear queries, zero-error testing, sparse decision trees}}
\setlist{leftmargin=1.8em,topsep=4pt,itemsep=3pt,parsep=0pt}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.6ex plus -.5ex minus -.4ex}
  {1.1ex plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.2ex plus -.4ex minus -.3ex}
  {.8ex plus .2ex}{\normalfont\large\bfseries}}
\makeatother
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newcommand{\F}{\mathbb{F}_5}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Torus}{\mathbb{R}/\mathbb{Z}}
\newcommand{\dist}{\operatorname{dist}_{\mathbb T}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}

\newcommand{\Qfix}{Q_{\mathrm{fix}}}
\newcommand{\Qad}{Q_{\mathrm{ad}}}
\newcommand{\Wopt}{W^{*}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\Cset}{\mathcal C}
\newcommand{\Oset}{\mathcal O}
\newcommand{\Nrr}{N_{RR}}
\newcommand{\Sc}{\mathcal S}
\newcommand{\EE}{\mathcal E}
\newcommand{\Ld}{\Lambda_D}
\newcommand{\Lr}{\Lambda_r}
\newcommand{\Hs}{H_{\ast}}
\newcommand{\eps}{\varepsilon}
\newcommand{\notes}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\textsf{\small doi\,#1}}}
\newcommand{\rightsnotice}{No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.}
\begin{document}

\thispagestyle{opening}
\begin{center}
{\fontsize{18.1}{22.8}\selectfont\bfseries\color{ink}
 Adaptive Zero Testing over Finite Fields\\
 with Bounded Phase Error and Sparse Queries\par}
\vspace{9pt}
{\large Rui Hao\par}
\vspace{2pt}
{\small\itshape 27 December 2026\par}
\end{center}
\vspace{2pt}
\begin{list}{}{\setlength{\leftmargin}{12pt}\setlength{\rightmargin}{12pt}}
\item[]\small
\textbf{Abstract.}
A linear query on a fixed vector in \(\F^d\) returns a phase with an arbitrary error of at most one eighth of a turn. We determine the deterministic worst-case number of queries needed to test for zero. A fixed list requires \(2d\) queries. The adaptive optimum is \(\ceil{(4d+1)/3}\) in every positive dimension except two, where four queries are necessary. The lower bound combines two final midpoint replies after a common prefix. For \(d=3k+2\ge5\), we construct an optimal-depth tree in which each query uses at most six original coordinates and every full-length path uses exactly \(3d-1\) coordinate occurrences. For every optimal-depth tree in these dimensions we prove a worst-case lower bound of \(\ceil{73d/29}\) occurrences. A stronger bound of \(3d-2\) holds within a specified class of local elimination strategies.
\end{list}

\section{Introduction}\label{sec:intro}
A phase measurement can be too imprecise to distinguish a zero residue from an adjacent residue. Its sign can still determine the next linear form to measure. This distinction affects both the number of measurements and the number of coordinates that must participate in them.

Fix a basis of \(\F^d\). A query chooses a row \(\ell\) and receives a point of the circle within \(1/8\) turn of \(\ell x/5\bmod 1\). The unknown vector \(x\) stays fixed throughout the experiment. A deterministic strategy must decide \(x=0\) correctly for every admissible sequence of replies. Let \(\Qfix(d)\) and \(\Qad(d)\) denote the minimum worst-case query counts with fixed and adaptive rows, respectively.

\begin{theorem}[Query complexity]\label{thm:depth}
For \(d\ge1\),
\[
 \Qfix(d)=2d,\qquad
 \Qad(d)=\ceil{\frac{4d+1}{3}}+\mathbf{1}_{\{d=2\}} .
\]
Both quantities vanish for \(d=0\).
\end{theorem}
The adaptive saving begins in dimension three. In dimension seven, for example, seven coordinate queries and three further measurements suffice. A direct implementation forms successively larger sums of known rows. We also give a strategy that keeps the rows sparse by comparing groups of three coordinates.
\vfill
\noindent{\color{mute}\rule{\linewidth}{.4pt}}\par
\smallskip
\noindent{\footnotesize\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000\textbf{Rights notice.} \rightsnotice\par}
\newpage

\subsection{Support in the specified basis}
For a legal path \(\pi\), write \(q(\pi)\) for its number of queries. Its support cost is
\[
 w(\pi)=\sum_{i=1}^{q(\pi)}|\supp\ell_i|,\qquad
 t=\max_\pi q(\pi),\qquad W=\max_\pi w(\pi).
\]
Each maximum ranges over complete executions, including early exits. A query that triggers rejection is counted. The two maxima may occur on different paths. We count a coordinate once per queried row in which its coefficient is nonzero after combination in \(\F\). Define
\[
 \Wopt(d)=\min\{W:\text{the strategy is correct and }t=\Qad(d)\}.
\]
\begin{theorem}[Support at optimal depth]\label{thm:main}
Let \(d=3k+2\) with \(k\ge1\). Then
\begin{equation}\label{eq:main}
 \ceil{\frac{73d}{29}}\ \le\ \Wopt(d)\ \le\ 3d-1 .
\end{equation}
The upper bound is realized by a tree of depth \(4k+3=(4d+1)/3\). Every path of that length costs \(3d-1\). The maximum row support is four for \(k=1\) and six for \(k\ge2\).
\end{theorem}
The lower bound allows arbitrary mixtures of coordinates from the first query onward. The upper bound compares triples and keeps one original triple after each comparison. Section~\ref{sec:local} proves \(W\ge3d-2\) under an explicit local elimination requirement. The bounds in \eqref{eq:main} leave both the value and the existence of a limiting optimal support ratio unresolved.

\subsection{Relation to zero-error codes and finite grids}
The five possible noiseless phases have confusability graph \(C_5\). For a fixed query matrix, linearity turns separation from zero into pairwise separation of all codewords. This places the fixed problem in Shannon’s zero-error framework \cite{Shannon}. Lovász computed the capacity of the pentagon \cite{Lovasz}. The fixed bound follows directly from the linear-code inequality of Calderbank, Frankl, Graham, Li and Shepp \cite[Corollary~2.1]{Calderbank} and from the polynomial approach of Guruswami and Riazanov \cite[Theorem~1]{GR}.

The degree estimate below is the punctured-space covering bound of Jamison \cite{Jamison}, dual to the affine blocking-set result of Brouwer and Schrijver \cite{BS}. It is also the one-point case of the Alon--Füredi grid bound \cite{AF,BCPS}. We give its short finite-field proof. In the adaptive problem a fixed prefix selects the next row, while the last two possible signs impose a joint constraint. The support analysis then uses the order in which individual coordinates enter those rows. Zero testing requires one binary decision. An unrestricted feedback code for transmitting the entire vector \cite[Theorem~7]{Shannon} addresses a different objective.
\newpage

\section{The phase oracle}\label{sec:oracle}
Write \(\mathbb T=\Torus\) and \(\dist(u,v)=\min_{m\in\Z}|u-v-m|\). Identify a residue \(j\in\F\) with its representative in \(\{0,\pm1,\pm2\}\) when forming a phase. At step \(i\) the strategy chooses \(\ell_i\) using the entire preceding real transcript. It receives \(y_i\in\mathbb T\) satisfying
\begin{equation}\label{eq:oracle}
 \dist(y_i,\ell_i x/5)\le 1/8.
\end{equation}
Errors may depend on the input, the current row and the preceding transcript. The only observation available to the strategy is the returned phase.

\subsection{Realization by one circuit}
Let \(\mathsf A:\Z^a\to\Z^n\) be an integer presentation with a specified isomorphism
\(C=\Z^n/\mathsf A\Z^a\simeq\F^d\). A fixed target \(b\) gives \(x=[b]\). A row \(\ell\) defines a homomorphism \(C\to\Z/5\). Pulling it back to the free generators and lifting the resulting residues to integers gives a row \(\lambda\) with
\[
 \lambda\mathsf A\equiv0\pmod5,\qquad \lambda b\equiv\ell x\pmod5 .
\]
Conversely, every such row annihilating the relations defines a homomorphism. In particular, all field rows are available. The standard presentation is \(\mathsf A=5I_d\).

On a punctured disk of radius greater than one, start each measurement at \(w=1\) with \(Y(1)=1\). On the logarithmic cover \(w=\exp\zeta\), the equation and return are
\[
 dY=\frac{\lambda b}{5}Y\,\frac{dw}{w},\qquad
 \widetilde Y(\zeta)=\exp\!\left(\frac{\lambda b}{5}\zeta\right),\qquad
 Y_{\rm ret}=\exp(2\pi i\,\lambda b/5).
\]
The return uses one counterclockwise circuit. Changing \(b\) by a relation or changing the lift of \(\lambda\) shifts the exponent coefficient by an integer and preserves the return. The decision \(x=0\) is equivalent to \(b\in\mathsf A\Z^a\).

A controller may combine known rows before a measurement. Each new row requires a fresh circuit. For example, a true phase \(1/5\) can yield \(1/10\). Doubling that reading gives \(1/5\), at distance \(1/5\) from the true doubled phase \(2/5\). The error exceeds the permitted radius. The support cost refers to the specified \(d\) field coordinates. Preparing the presentation, finding or verifying lifts, and implementing a possibly dense integer row incur separate costs.

\subsection{The two midpoint replies}
The closed error arcs for residues \(0\) and \(j\) intersect exactly when \(\dist(0,j/5)\le1/4\), hence exactly for \(j=0,\pm1\). In particular, for \(\sigma=\pm1\),
\begin{equation}\label{eq:mid}
 y=\sigma/10\text{ is legal for }\ell x
 \quad\Longleftrightarrow\quad \ell x\in\{0,\sigma\}.
\end{equation}
Both midpoints are legal on zero at every step. If one fixed vector satisfies the indicated constraints simultaneously, induction on the transcript shows that it generates exactly the same queries and replies. This argument allows a tree that branches on exact real values.
\newpage

\subsection{A decoder for all legal replies}\label{sec:decoder}
For a received phase let \(z\) be its representative in \([-1/2,1/2)\). If \(|z|>1/5\), stop and declare the input nonzero. Otherwise take \(\sigma=+1\) for \(z\ge0\) and \(\sigma=-1\) for \(z<0\). In particular equality at the threshold permits continuation. A true zero residue always continues. Either residue \(\pm2\) forces rejection since \(2/5-1/8=11/40>1/5\). For a residue \(\pm1\) the sign is preserved since \(1/5-1/8=3/40>0\) and \(1/5+1/8<1/2\). Thus
\begin{equation}\label{eq:bit}
 \text{continuation with sign }\sigma\quad\Longrightarrow\quad
 (\sigma\ell)x\in\bits .
\end{equation}
A controller knows the oriented row \(\sigma\ell\), even when it cannot determine its value. All subsequent constructions use only this information and the rejection test. Rounding the received phase to the nearest eighth of a turn, with either choice at ties, also suffices. The combined error is at most \(3/16\). The adjacent phases retain a sign margin of \(1/80\), and the distant phases lie at least \(17/80\) from zero.

\section{Exact query complexity}\label{sec:counts}
\begin{lemma}[One-point degree bound]\label{lem:degree}
Over a finite field of order \(q\), let \(r_i\) be linear forms in \(d\) variables and let \(0\in D_i\subseteq\mathbb F_q\). If the conditions \(r_i x\in D_i\) have only the zero solution, then
\[
 \sum_i(q-|D_i|)\ge(q-1)d.
\]
\end{lemma}
\begin{proof}
The polynomial \(P(x)=\prod_i\prod_{a\notin D_i}(r_i x-a)\) is nonzero precisely at the origin. Its sum over the field grid is nonzero. Every monomial of total degree below \((q-1)d\) has some exponent \(j<q-1\). The sum of \(u^j\) over the field vanishes for \(j=0\) by the characteristic and for \(1\le j<q-1\) by cyclicity of the multiplicative group. Summing first in this variable gives zero, a contradiction if all monomials have low degree.
\end{proof}

\notes{Fixed rows.}
For any nonzero \(x\), some row must take value \(\pm2\). Otherwise each row admits a common reply for \(0\) and \(x\), giving a common complete record. Conversely, such a separating row forces rejection by \eqref{eq:bit}. A fixed list of \(m\) rows therefore satisfies Lemma~\ref{lem:degree} with every \(D_i=\{0,\pm1\}\), giving \(2m\ge4d\). Reading \(e_j\) and \(2e_j\) separately for every coordinate attains equality. Here \(e_j\) denotes the \(j\)-th coordinate functional.

Equivalently, the image of the query map is a \(d\)-dimensional independent linear code in the strong graph power \(C_5^{\boxtimes m}\). Indeed the map is injective, and the difference of any two distinct images has a coordinate equal to \(\pm2\). This gives the specialization of the coding bounds cited in Section~\ref{sec:intro}.

For comparison, a short character argument gives the same fixed bound. The function
\[
 f(j)=1+(\sqrt5-1)\cos(2\pi j/5)
\]
has \(f(0)=\sqrt5\), vanishes at \(\pm2\), and has nonnegative Fourier coefficients with constant term one. Thus \(\sum_x\prod_i f(\ell_i x)=5^{m/2}\), since only the origin contributes. Character orthogonality leaves the constant choice, contributing \(5^d\), and possibly other nonnegative terms. Hence \(m\ge2d\).
\newpage

\subsection{The last query and the two-dimensional exception}
Consider a correct adaptive tree of depth \(t\), padding shorter paths by zero rows solely for this argument. Fix arbitrary midpoint replies through step \(t-1\) and set \(r_i=\sigma_i\ell_i\) on this prefix. The last row \(\ell_t\) is now determined. A point satisfying
\[
 r_i x\in\bits\quad(i<t),\qquad \ell_t x\in\{0,\pm1\}
\]
can share the entire prefix and at least one final midpoint with zero. Both final replies must lead to a zero verdict. Thus the displayed system has only the zero solution. Its polynomial can be written as
\[
 \left(\prod_{i<t}(r_i x+1)\big((r_i x)^2-4\big)\right)
 \big((\ell_t x)^2-4\big).
\]
Lemma~\ref{lem:degree} gives
\begin{equation}\label{eq:depth}
 3(t-1)+2=3t-1\ge4d.
\end{equation}
Combining the two signs saves one degree at the global last step. At an earlier stopping node the opposite reply might still have descendants.

In dimension two suppose \(t=3\) and give the first two positive midpoints. If their rows are dependent, a common kernel line contains a nonzero point on which the third row takes value \(0\) or \(1\), by scaling. Otherwise use the two rows as coordinates. The final row must take values in \(\{\pm2\}\) on each of \((1,0),(0,1),(1,1)\). The first two values have sum in \(\{0,\pm1\}\), a contradiction. The fixed four-query test suffices.

\subsection{A construction in every dimension}
After the \(d\) unit queries, the oriented rows are binary on every input compatible with the transcript. Each represents a singleton. A binary row represents a set of coordinates if it vanishes precisely when those coordinates all vanish, on the current compatible set. To merge up to four disjoint sets, query the sum of their representatives and retain its orientation. Their integer sum lies between zero and four, so it vanishes modulo five precisely at weight zero. Equation~\eqref{eq:bit} preserves the invariant.

For \(d\ge3\), merge four at a time while more than five representatives remain. At \(r=3\) or \(4\), query their sum and then twice its orientation. At \(r=5\), first query the sum. For a positive sign the surviving nonzero weights are \(1,5\). Query coefficients \((3,3,2,2,2)\), which give \(\pm2\) at weight one and \(2\) at weight five. For a negative sign the nonzero weights are \(4,5\). Coefficients \((4,4,4,0,0)\) give \(\pm2\) for both. Accept zero if the last query continues.

The full count is \(d+(d-r)/3+2=\ceil{(4d+1)/3}\). Zero reaches this depth. The fixed strategy handles \(d=1,2\), and the empty vector needs no queries. This proves Theorem~\ref{thm:depth}.

\notes{Seven coordinates.}
With oriented unit rows \(b_i\), query \(L=b_1+b_2+b_3+b_4\), then \(M=\sigma_8L+b_5+b_6+b_7\), and finally \(2\sigma_9 M\). After the ninth reply, \(Mx\) can be nonzero only at \(\pm1\). The tenth measurement separates these residues from zero.
\newpage

\section{A sparse tree at optimal depth}\label{sec:tree}
Assume \(d=3k+2\ge5\). We organize the first \(3k\) coordinates into \(k\) ordered triples. The tree measures their unit rows separately and retains the oriented rows \(b_i=\sigma_i e_i\). For a compatible input, the weight of a triple is the ordinary integer sum of its three binary values. The controller stores row indices and signs. All weight comparisons below are statements about the compatible inputs.

\subsection{One query eliminates one triple}
For two active triples \(I,J\), query
\begin{equation}\label{eq:compare}
 \ell=\sum_{i\in I} b_i-\sum_{j\in J} b_j .
\end{equation}
Keep \(I\) for sign \(+1\) and \(J\) for sign \(-1\). If the weights are \(P,Q\), their difference lies in \([-3,3]\). The only integers in this range congruent to \(0,1,-1\) modulo five are \(0,1,-1\), respectively. On continuation, the integer \(P-Q\) therefore belongs to \(\{0,\sigma\}\). The retained triple has weight \(\max(P,Q)\), including either choice at a tie. A four-coordinate comparison would fail here, since \(4-0\equiv-1\pmod5\).

Pair adjacent active triples in each round, advancing an unpaired last triple unchanged. By induction each active triple attains the maximum weight in the cluster of original triples it represents, for every compatible input. After \(k-1\) comparisons the survivor has weight zero exactly when all first \(3k\) coordinates vanish. Its entries are still three oriented unit rows. Each comparison uses six distinct coordinates and both signs give legal continuations of the construction. For \(k=1\) this stage is empty.

\subsection{A mixed query in the last four measurements}
Call the survivor \(a,b,c\). Query \(e_{d-1}\) and denote its orientation by \(u\). With \(e=e_d\), query \(R=e+a-b\), take its sign \(\tau\), and put \(v=\tau R\). On continuation the five values of \(a,b,c,u,v\) are binary. They vanish together exactly at \(x=0\), because \(a=b=0\) implies \(v=\tau e\) in value.

Query their sum \(S\) and use its sign \(\eta\) to choose the final row \(L_\eta\). The rows expand as follows.
\begin{align}
 S&=a+b+c+u+v=(1+\tau)a+(1-\tau)b+c+u+\tau e, \label{eq:sum}\\
 L_+&=-2\tau a+2\tau b+2c-2u+2v=2c-2u+2\tau e, \label{eq:plus}\\
 L_-&=-a-b-c. \label{eq:minus}
\end{align}
The equalities are identities of rows in the original basis. The support of \(S\) is four, since exactly one of \(1+\tau,1-\tau\) vanishes. Each last row has support three.

For \(\eta=+1\), a surviving nonzero input gives weight one or five among the five bits. The coefficients in the first expression for \(L_+\) are all \(\pm2\) and sum to two. For \(\eta=-1\) the nonzero weights are four and five. At least two of \(a,b,c\) have value one, so \(L_-\) takes value \(-2\) or \(-3\equiv2\). Thus every remaining nonzero input forces rejection. Accept zero on continuation of the final query.
\newpage

\subsection{Accounting by rows and by columns}
On every full-length path, including a final rejection, the cost is independent of all signs. The last four row widths are \(1,3,4,3\), giving
\begin{align*}
 q(\pi)&=3k+(k-1)+4=4k+3,\\
 w(\pi)&=3k+6(k-1)+11=9k+5=3d-1.
\end{align*}
An earlier rejection costs only the corresponding prefix. Zero realizes every complete midpoint path. Hence both maxima are attained, proving the upper bound of Theorem~\ref{thm:main}.

For a second count, let \(h_i\) be the number of comparisons played by triple \(i\), and \(h=h_G\) for the survivor \(G\). Since \(\sum_i h_i=2(k-1)\), the eliminated triples contribute \(3\sum_{i\ne G}(h_i-2)=-3h\) occurrences relative to three per coordinate. Let \(p\) be the one of \(a,b\) present in \(S\) and \(p'\) the other. The final five coordinates contribute as follows.
\begin{center}
\begin{tabular}{ccccccc}
\toprule
\(\eta\)& \(p\)& \(p'\)& \(c\)& \(u\)& \(e\)& Excess over \(15\)\\
\midrule
 \(+1\)& \(h+3\)& \(h+2\)& \(h+3\)&3&3&\(3h-1\)\\
 \(-1\)& \(h+4\)& \(h+3\)& \(h+3\)&2&2&\(3h-1\)\\
\bottomrule
\end{tabular}
\end{center}
Every multiplicity \(m_j\) is at least two. Write \(n_2=\#\{j:m_j=2\}\) and \(F=\sum_j\max(m_j-3,0)\). The column count gives \(F-n_2=-1\). The balanced schedule uses at most \(\ceil{\log_2 k}\) comparison rounds, so \(m_j\le\ceil{\log_2 k}+4\).

\subsection{A nonzero witness for each penultimate transcript}
Fix any midpoint signs through the query \(S\). Set each \(x_i\) for \(i<d\) to the sign of its own unit query and set \(x_d=\tau\). This single vector can be chosen before replay. All oriented unit values are one, all comparisons tie, \(R x=\tau\), \(v x=1\), and \(Sx=0\). Both \(L_+\) and \(L_-\) take value two. The fixed vector and zero share all \(t-1\) prescribed midpoint replies. At the last query the nonzero vector can return \(11/40=2/5-1/8\), while zero can return either midpoint. The full cost is therefore attained even on a nonzero input after each such prefix.

\notes{An eleven-dimensional record.}
A sparser witness uses only \(x_9=1\). Take positive unit signs and comparison signs \(+,-\), so that the third triple wins. The last four rows, all with positive midpoints on zero, are
\[
 e_{10},\quad e_{11}+e_7-e_8,\quad 2e_7+e_9+e_{10}+e_{11},\quad
 2e_9-2e_{10}+2e_{11}.
\]
The first fourteen replies agree for this vector and zero. The fifteenth has true residue two on the nonzero vector. Each execution costs \(32\). Section S1 of the supplement gives the lifts for two integer representatives of each input. Section S2 tabulates the phases and errors in turns.
\newpage

\section{Constraints at equality in the degree bound}\label{sec:structure}
We now prove the lower bound in Theorem~\ref{thm:main}. Throughout Sections~\ref{sec:structure}--\ref{sec:sum}, fix any correct deterministic tree satisfying
\begin{equation}\label{eq:tight}
 3t-1=4d .
\end{equation}
The goal is to construct a \emph{single} legal path of cost at least \(73d/29\). We will select its midpoints online. Repeated coordinates force additional support. The main difficulty is that several local reasons for a repetition can refer to the same coordinate.

\subsection{Normalizing the path}
Every midpoint path has length \(t\). If it stops after \(q\) queries, the \(q\) oriented conditions with allowed set \(\bits\) already isolate zero, so \(3q\ge4d=3t-1\). Write the oriented rows in order. Divide each column by its first nonzero entry and multiply the corresponding input coordinate by the same entry. This invertible diagonal change preserves all row supports and the set of possible transcripts after translating the input back. It can be performed as each column first appears.

Write \(r_i\) for the resulting rows. We use two systems. The conditions \(r_i x\in\bits\) for all \(i\) describe exact replay of this path. For degree arguments only, let \(D_i=\bits\) for \(i<t\) and \(D_t=\{0,\pm1\}\). The enlarged system still isolates zero by Section~\ref{sec:counts}, and its degree budget in Lemma~\ref{lem:degree} is exactly \(4d\).

\begin{lemma}\label{lem:rigid}
Every column occurs at least twice. A column occurring exactly twice has coefficients \((1,-1)\). No two rows can both be supported on the same single column.
\end{lemma}
\begin{proof}
A missing column or a column occurring once permits a nonzero assignment supported on that column alone. So does a two-entry column \((1,1)\).

Suppose a column has just two entries \(1,\alpha\) in rows \(i<j\), with \(\alpha=\pm2\). For remaining contributions \(v_i,v_j\), elimination gives the single condition
\[
 v_j-\alpha v_i\in D_j-\alpha D_i .
\]
This is exact. If \(v_j-\alpha v_i=b-\alpha a\) with \(a\in D_i\) and \(b\in D_j\), the eliminated variable takes value \(a-v_i\). For \(j<t\) the new set is \(\{0,1,-\alpha,1-\alpha\}\), whose entries are distinct for either choice of \(\alpha\). For \(j=t\) the additional values \(-1,-1-\alpha\) complete the field. The degree costs are
\[
\begin{array}{c|ccc}
 & \text{two original rows}&\text{projected condition}&\text{decrease}\\ \hline
 j<t &3+3&1&5\\
 j=t &3+2&0&5
\end{array}
\]
The projected system still isolates zero. Its degree budget is \(4d-5<4(d-1)\), contradicting Lemma~\ref{lem:degree}.

Two singleton rows on the same column likewise combine into a single restriction on that variable. Its allowed set contains zero, so its complement costs at most four degrees. The old pair costs at least five, and the dimension is unchanged.
\end{proof}
\newpage

\subsection{Counting appearances}
Call a column positive, negative or doubled according as its second coefficient is \(+1,-1\) or \(\pm2\). Let \(A,M\) count positive and doubled columns, and let \(B\) count negative columns appearing at least three times. Retain \(F=\sum_j\max(m_j-3,0)\). Lemma~\ref{lem:rigid} gives
\begin{equation}\label{eq:w}
 w=2d+A+M+B+F,\qquad g=w-\frac52d .
\end{equation}
The basic observation that every column occurs at least twice also holds without \eqref{eq:tight}, on any complete midpoint path. Thus minimizing support alone gives \(2d\), attained by coordinate doubling. We now use the optimal-depth constraint.

At each row, pair its new columns consecutively in index order. If their number is odd, call the last one the \emph{residual column} of this row. These are the first-occurrence pairs. Separately, among columns appearing for the second time, order the \(+1\) and \(-1\) lists by index and pair corresponding entries up to the shorter length. These are the second-occurrence pairs. Changing the trial sign exchanges the two lists and preserves the unordered pairs. The negative member of the first such pair, when present, is the row’s \emph{auxiliary column} after the reply.

Write \(a_i\) for the number of positive second occurrences in row \(i\), and use a bar for the opposite sign on this same prefix. Set
\[
 z_i=a_i-\bar a_i,\qquad
 \Delta=\sum_i|z_i|,\qquad
 2g=M+\sum_i z_i+2B+2F .
\]
Indeed \(A=\sum_i a_i\) and \(\sum_i(a_i+\bar a_i)=d-M\). Exactly \(\Delta\) second occurrences of magnitude one are unpaired.

\subsection{Selecting a midpoint}\label{sec:score}
We use six types of tests, denoted \(R,U,T,L,V,Z\). Each test can request a sign condition at one or two rows. Every request admits at least one sign. A failed request ends the test at zero. A successful request multiplies its weight by \(5/2\). Waiting and ending without a request preserve its weight. In order, the initial weights are
\[
 (11/5,\,1,\,4,\,2,\,1,\,1).
\]
Let \(H_i\) be the total current weight of tests making requests at row \(i\), and \(Y_i\) the total \emph{after multiplication} for those passing under a trial sign. Of the \(a_i\) columns, let \(p_i\) count those paired at both first and second appearance. Choose the sign maximizing
\begin{equation}\label{eq:score}
 \Sc_i=31a_i-p_i+Y_i ,
\end{equation}
breaking ties by the positive midpoint. The set of requests and the weight of each are fixed before choosing between the signs. A request may pass on both signs. After the decision we record the actual signs, partners and auxiliary column, then advance the tests. Section~\ref{sec:tests} spells out the rules for this update.
\newpage

\section{Local tests for repeated coordinates}\label{sec:tests}
Each test with positive terminal weight has one of two outcomes. It either ends directly on an unpaired second occurrence, or it certifies an additional occurrence of one of its listed columns. In the second outcome, at least one listed positive column must occur a fourth time or one listed negative column a third time.

To verify a certificate, suppose instead that all its positive columns end at their third entry and all its negative columns at their second. We give their variables a simultaneous nonzero assignment with every row value in \(\bits\). Set all unlisted variables to zero. By \eqref{eq:mid} this yields one fixed nonzero vector reproducing the complete transcript, a contradiction. Each test can use its own assignment.

\subsection{Three elementary assignments}\label{sec:edges}
A negative column with just two entries is an edge \(E_{ab}\) with \(+1\) at row \(a\) and \(-1\) at row \(b>a\). Assigning its variable transports an arbitrary field value between these rows. Within each connected component of the selected edges, any change of row values summing to zero is possible. Eliminate leaves of a spanning tree, choosing each edge value to obtain the required change at its leaf.

Let a positive column \(x\) have entries \((1,1,\gamma)\) in rows \(f<j<k\). Here and below we also use a column name for its assigned scalar. Use the representative in \(\{0,\pm1,\pm2\}\) to define \(|\gamma|\). If \(|\gamma|=1\), request \(\gamma=1\) and take \(x=1\), with all edges set to zero. For \(|\gamma|=2\) we use the following rules.

\notes{Rule I. Edges incident to \(f\) and \(j\) and avoiding \(k\).}
If \(f,j\) are connected by the listed edges, request \(\gamma=2\) and take \(x=3\). The combined contribution \(6\) is one in the field and can be placed on a single row. Otherwise request \(\gamma=-2\) and take \(x=2\). Each component has at least two vertices, so its contribution of two can be split into two ones. In both cases row \(k\) has value one.

\notes{Rule II. Edges \(E_{hj},E_{vk}\).}
Request \(\gamma=2\). If \(h=f\), use Rule I with just \(E_{hj}\). Otherwise the following assignments give only zeros and ones, even when \(v=h\).
\begin{center}
\begin{tabular}{lccc}
\toprule
Condition & \(x\)& \(E_{hj}\)& \(E_{vk}\)\\
\midrule
\(v\notin\{f,j\}\)&1&0&1\\
\(v=j\)&1&1&1\\
\(v=f\)&2&1&\(-1\)\\
\bottomrule
\end{tabular}
\end{center}
For example, the last assignment gives the following values at \(f,j,h,k\), respectively.
\[
 (2-1,\,2-1,\,1,\,4+1)=(1,1,1,0)\quad\text{in }\F^4.
\]
\notes{Rule III. A new column at \(k\).}
Request \(\gamma=2\). If the new column later gives an edge \(E_{kb}\), take \(x=1\) and \(E_{kb}=-1\). These values also work for \(\gamma=1\). The request at \(k\) needs only the fact that \(b>k\).
\newpage

\subsection{Columns first seen together}\label{sec:R}
Start one \(R\) test for each first-occurrence pair. A direct ending uses a named column unpaired at its second occurrence, including a doubled column. The negative columns used below have specified roles for the later count. A member of the first pair itself is called direct, a negative column paired with a positive column at its second occurrence is called its partner, and a row’s designated negative column may serve as an auxiliary. A direct role in a certificate is distinct from a direct ending of the test.

\notes{Simultaneous second occurrences.}
If either is unpaired, end directly on one such member, choosing the lower index in a tie. If both are paired and have the same sign, request that both be negative. The resulting two direct edges are identical, so assigning opposite nonzero values gives the required witness. If their signs differ, make no request here. At the actual positive member’s third appearance, use Rule I with the negative member as the single direct edge connecting its first two rows.

\notes{Distinct second occurrences.}
Let \(f\) be the common first row. Name the earlier second occurrence \(x\) at \(j\) and the other \(y\) at \(b>j\). If \(x\) is unpaired, end directly on \(x\). Otherwise make no request at \(j\).

If \(x\) is negative, wait for \(b\). If \(y\) is unpaired, end directly on \(y\). Otherwise request that \(y\) be positive. At its third appearance use Rule I with the direct edge \(x\) and the partner of \(y\). This rule does not depend on any further occurrences of \(x\).

If \(x\) is positive, let its partner be \(E_{hj}\) and let \(k\) denote its third row. Act on the first of the two events at \(b,k\), as follows.
\begin{enumerate}[label=(\roman*)]
\item If \(b<k\), end directly on \(y\) when it is unpaired. Otherwise request that \(y\) be negative. At \(k\) use Rule I with \(E_{hj}\) and \(y=E_{fb}\).
\item If \(b=k\), end directly on an unpaired \(y\). Otherwise request \(\gamma_x\in\{1,2\}\). Apply Rule II using \(E_{hj}\) and the actual negative member of the second-occurrence pair containing \(y\). This is \(y\) in the direct role if it is negative, or its partner if it is positive.
\item If \(k<b\), use Rule I at \(k\) with \(E_{hj}\) and the prospective edge \(E_{fb}\). Connectivity is already known since \(h<j<k<b\) and the two edges meet exactly when \(h=f\). At \(b\), end directly if \(y\) is doubled. Otherwise request that \(y\) be negative, even if it is unpaired.
\end{enumerate}
In each case failure ends the test immediately. Future row names describe events awaited by the rule. Their indices and the identities of future partners need never be predicted.

\notes{Why the order matters.}
In case (iii), for instance, let \(h\ne f\) and suppose a trial sign at \(k\) gives \(\gamma_x=-2\). The first request passes because the two prospective edges are disjoint. If the later second occurrence of \(y\) is negative, take \(x=2\), \(E_{hj}=1\) and \(E_{fb}=-1\). The rows \(f,h,j,b,k\) have values \(1,1,1,1,1\) modulo five under the assumed truncations. If instead \(y\) is doubled, the test ends directly with weight \(11/2\). These two outcomes share the same decision at \(k\).
\newpage

\subsection{Residual columns and their partners}\label{sec:other}
Consider a positive column that was residual at its first row and paired at its second. At its third occurrence it is treated in one of the following ways.

\notes{Type \(U\).}
If the first row contained a second-occurrence pair, start a \(U\) test. Use Rule I with the auxiliary column from that row and the positive column’s partner. The edges meet the first and second rows, respectively, and neither touches the third.

Let \(\Cset\) consist of the remaining positive columns that were residual at the first occurrence and paired at the second. Their first rows contain no second-occurrence pairs. Sort the members of \(\Cset\) reaching their third occurrence in the present row by index.

\notes{Type \(T\).}
For each third coefficient of magnitude one start a separate \(T\) test requesting \(+1\). Pair the remaining columns consecutively. For each such pair start one \(T\) test requesting \(\gamma_1+\gamma_2\in\bits\). Opposite coefficients sum to zero under both signs. Equal coefficients of magnitude two sum to \(1\) under one of the signs. For the two coefficients before the choice of sign, the allowed midpoint signs are
\[
\begin{array}{c|cccc}
(\gamma_1,\gamma_2)&(2,2)&(2,-2)&(-2,2)&(-2,-2)\\ \hline
\text{allowed signs}&-1&\pm1&\pm1&+1
\end{array}
\]
In particular, one pair makes only one request, even if both signs satisfy it. Its passing weight is \(10\).

List both positive columns and their negative partners for the paired test. Their first rows \(f_1,f_2\) are distinct, since a row has at most one residual column. Neither first row is a second row of either member, since those second rows contain pairs. If the second rows are distinct, assigning one to each positive column suffices. Otherwise call the common second row \(j\) and write the partner edges as \(E_{h_1 j},E_{h_2 j}\).
\begin{itemize}
\item If some \(h_i\notin\{f_1,f_2\}\), take both positive values equal to one and assign one to that edge to move the excess at \(j\) to \(h_i\).
\item If \(h_1=h_2\), opposite nonzero values on the two edges give a kernel vector.
\item In the remaining case the two starts are precisely \(f_1,f_2\). Assign \(a,-a\) to the positives and the opposite value at each start to the edge beginning there. Both first rows and \(j\) now vanish. Choose \(a\ne0\) with \(a(\gamma_1-\gamma_2)\in\bits\), possible by inversion when the difference is nonzero.
\end{itemize}

\notes{Types \(L,V\) and the set \(\Oset\).}
At most one magnitude-two member \(u\) is left. If there is a new residual column \(y\), start \(L\) and use Rule III. At the second occurrence of \(y\), end directly if it is doubled and otherwise request that \(y\) be negative. This edge has the direct role. If there is no new residual column but a second-occurrence pair is present, start \(V\) and use Rule II with the partner of \(u\) and the current auxiliary column. If neither is present, place \(u\) in \(\Oset\) without a main test. This last case creates no request of its own. We will count it using the first and third rows of \(u\).
\newpage

\subsection{Supplementary tests of type \texorpdfstring{\(Z\)}{Z}}\label{sec:Z}
Call a positive column outside \(\Cset\) eligible for a supplementary test at its third occurrence. This includes columns subject to \(U\). Whenever several eligible columns occur, choose the one of least index. Two mutually exclusive cases can start a \(Z\) test.

\notes{A new residual column.}
If the row has a new residual \(y\), no third occurrence from \(\Cset\), and an eligible \(x\), request \(\gamma_x\in\{1,2\}\). Continue as for \(L\) at the second occurrence of \(y\), with the same direct ending or negative request. Rule III certifies success. Starting this test requires no knowledge of the eventual status of \(y\).

\notes{A column entering \(\Oset\).}
Suppose \(u\) enters \(\Oset\) at row \(k\), with first two rows \(f<j\) and partner \(E_{hj}\). Require that \(f\) had exactly one new column and no second occurrences. If an eligible \(x\) has its third entry at \(k\), start a test listing \(x,u\) and the partner of \(u\) alone. Write \(a<b<k\) for the first two rows of \(x\). The condition on \(f\) gives \(f\notin\{a,b,h\}\). If \(|\gamma_x|=1\), request \(+1\) and use \(x\) alone. Otherwise both third coefficients have magnitude two. The table gives the request and an assignment in the order \(x,u,E_{hj}\).
\begin{center}
\begin{tabular}{lll}
\toprule
Position & Request & Assignment\\
\midrule
\(b=j,\ a=h\) & \(\gamma_x=2\) & \((3,0,2)\)\\
\(b=j,\ a\ne h\) or \(a=j\) & \(\gamma_x+\gamma_u\in\bits\) & \((1,1,1)\)\\
All other cases & \(\gamma_x+\gamma_u\in\bits\) & \((1,1,0)\)\\
\bottomrule
\end{tabular}
\end{center}
The first assignment gives \(0,1,1\) at \(a,b,k\). The second moves one unit from the repeated row \(j\) to \(h\), which is distinct from the other occupied early rows. In the third case the four early rows are distinct. No supplementary test uses the partner of the eligible column \(x\).

\subsection{A count of the paired positive columns}
Use \(R,U,T,L,V,Z\) also for the numbers of tests started, including failed tests. Let \(c_T\) count the positive columns tested in type \(T\), so \(c_T\le2T\). Let \(P_R\) count the positives paired at both appearances and let \(D_R\) count members of first pairs unpaired at their second appearance. Each second pair contains exactly one positive. Partitioning these positives gives
\begin{equation}\label{eq:partition}
 \frac{d-M-\Delta}{2}=P_R+U+c_T+L+V+|\Oset| .
\end{equation}
The supplementary tests do not create new members of this partition. The table summarizes the resources of the six types. The last column gives the largest possible weight after all requests have passed.
\begin{center}
\small
\begin{tabular}{@{}clrrr@{}}
\toprule
Type & Trigger & Initial weight & Max. requests & Max. weight\\
\midrule
\(R\)& First pair & \(11/5\)&2&\(55/4\)\\
\(U\)& Auxiliary at first row & \(1\)&1&\(5/2\)\\
\(T\)& One or two members of \(\Cset\) & \(4\)&1&\(10\)\\
\(L\)& New residual present & \(2\)&2&\(25/2\)\\
\(V\)& Auxiliary at third row & \(1\)&1&\(5/2\)\\
\(Z\)& Eligible third occurrence & \(1\)&2&\(25/4\)\\
\bottomrule
\end{tabular}
\end{center}
\newpage

\section{Counting the cost of the tests}\label{sec:charges}
For each \(u\in\Oset\), call its first and third rows \(f,k\) its endpoints. All \(2|\Oset|\) endpoints are distinct. A row has at most one new residual column and at most one column entering \(\Oset\). The former is present at \(f\) and absent at \(k\). Neither endpoint has a second-occurrence pair.

Mark the row of each first pair, each doubled column’s second and third entries, each negative column’s third entry, each fourth or later entry, and each launch of \(T,L,Z\). A row may carry several marks. Write \(X\) for the number of columns of \(\Oset\) with neither endpoint marked. Choosing one endpoint mark for each remaining column is injective. Thus
\begin{equation}\label{eq:marks}
 |\Oset|\le R+2M+B+F+T+L+Z+X .
\end{equation}

\begin{lemma}[Unmarked endpoints]\label{lem:endpoint}
Each of the \(X\) columns supplies a distinct row \(i\) with
\(z_i\ge1\) and \(\Sc_i-\overline{\Sc}_i\ge(69/4)z_i\) under the chosen sign.
\end{lemma}
\begin{proof}
Take unmarked \(f,k\) for \(u\). Neither can contain another third occurrence from \(\Cset\). Types \(T,L\) would mark the row, \(V\) requires a second pair, and another entry into \(\Oset\) would violate distinctness. Marks also exclude all third occurrences of nonpositive columns, later entries and doubled second occurrences.

Row \(f\) has exactly one new column \(u\). Any other positive third occurrence would launch the first form of \(Z\). If \(f\) contains a second occurrence, choose \(f\). Otherwise \(f\) is supported on \(u\) alone. The second form of \(Z\) then excludes any additional positive third occurrence at \(k\). Row \(k\) has no new columns, and by Lemma~\ref{lem:rigid} cannot also be supported on \(u\) alone. Choose \(k\) in this case.

The chosen row contains \(u\) and \(\delta\ge1\) unpaired second occurrences of magnitude one, all with the same sign. Both \(p_i\) and \(\bar p_i\) are zero. No new request arises. For a second-occurrence column from a first pair the only possible old request is the second step of \(R\) in case (iii) of Section~\ref{sec:R}. Its passing value is \(55/4\). A residual column can carry the second step of \(L\) or of the first form of \(Z\), worth \(25/2\) or \(25/4\). These starts are mutually exclusive because \(L\) requires a third occurrence from \(\Cset\). There is at most one request \emph{per column}, even if several reach this row.

The all-positive choice gives \(z_i=\delta\) and wins by at least \mbox{\((31-55/4)\delta=69\delta/4\)}.
\end{proof}

\notes{Several pending requests at one endpoint.}
Suppose \(r,\ell,z\) of the pending requests are of types \(R,L,Z\), respectively. All favor the sign making the second occurrences negative. With \(\delta\ge r+\ell+z\), the exact gap is
\begin{align*}
 20(\Sc_i-\overline{\Sc}_i)
   &=620\delta-275r-250\ell-125z\\
   &=345r+370\ell+495z+620(\delta-r-\ell-z).
\end{align*}
The two examples below occur in the supplied records. The first attains the constant \(69/4\) per column and the second involves all three types.
\begin{center}
\small
\begin{tabular}{@{}rrccccr@{}}
\toprule
\(d\)& Row & \(\delta\)&\((r,\ell,z)\)&\(20\Sc_i\)&\(20\overline{\Sc}_i\)&Gap times \(20\)\\
\midrule
17&12&2&\((2,0,0)\)&1,240&550&690\\
20&15&3&\((1,1,1)\)&1,860&650&1,210\\
\bottomrule
\end{tabular}
\end{center}
\newpage

\subsection{Terminal weights and distinct charges}
Every test terminates. All awaited second occurrences exist, and every positive column has a third occurrence. Denote by \(\Ld\) the total weight of direct endings on unpaired columns and by \(\Lr\) the sum of the remaining terminal weights. For each positive terminal weight in \(\Lr\), assign the entire weight to one listed column with the required extra occurrence. Section~\ref{sec:tests} proves such a column exists. Fix any such assignment.

\notes{Direct endings.}
Each unpaired column can be used for at most one direct ending. A member of a first pair is available only to its \(R\) test, while a residual column can be used by at most one of \(L,Z\). Allow \(3/5\) for every column counted by \(D_R\). An unpaired second entry of magnitude one can give a direct ending of an \(R\) test only before its first request, leaving \(11/5-3/5=8/5\). A doubled entry in \(R\) can follow one successful request, leaving at most \(11/2-3/5=49/10\). In \(L,Z\) it accounts for at most five. Hence
\begin{equation}\label{eq:direct}
 \Ld\le 8\Delta/5+5M+3D_R/5 .
\end{equation}

\notes{Charges for repetitions.}
A positive column participates in at most one main test and one \(Z\). Its fourth occurrence can therefore be charged at most \(55/4+25/4=20\). For a negative column, the three roles are individually unique.
\begin{center}
\small
\begin{tabular}{@{}lp{7.3cm}cc@{}}
\toprule
Role & Reason for uniqueness & Maximum & Otherwise\\
\midrule
Direct & Its own first pair, or its use as a new residual column by \(L\) or \(Z\). & \(55/4\) & \(25/2\)\\[3pt]
Partner & The main test of its unique positive partner, or the \(Z\) test when that partner enters \(\Oset\). & \(55/4\) & \(10\)\\[3pt]
Auxiliary & Only at its second row. \(U\) requires a new residual there and \(V\) excludes one. & \(5/2\) & \(0\)\\
\bottomrule
\end{tabular}
\end{center}
The amounts follow from the initial weights and at most two multiplications. A negative column charged the maximum in all three roles accounts for \(30\). Let \(\Hs\) count these columns. Each other negative column with a third occurrence falls short by at least \(5/4\). Consequently
\begin{equation}\label{eq:capacity}
 \Lr\le C_r=30B+20F-\tfrac54(B-\Hs).
\end{equation}

\notes{Earlier successful requests.}
Put \(Y=\sum_i Y_i\). Each positive terminal weight in \(\Lr\) uses its test’s last successful request. Each fully charged negative column also has two distinct \(R\) tests reaching \(55/4\), each through \(11/5\to11/2\to55/4\). Their first successes are unused. Indexing by test and success number prevents double counting, since each positive terminal weight was assigned once. Thus \(Y\ge\Lr+11\Hs\).

\notes{A forced triple charge.}
On the \(d=23\) path in the supplement, column \(5\) is the unique possible payer for three tests involving positive columns \(6,7,14\). Its direct, partner and auxiliary charges are \(55/4,55/4,5/2\), respectively. Their sum is \(30\). The path costs \(66\) over \(31\) rows, a count specific to that path.
\newpage

\section{The support inequality}\label{sec:sum}
We finish the lower bound by comparing the two scores on the same row. The coefficient \(31\) in \eqref{eq:score} controls the costs of unsuccessful requests. To obtain the coefficient \(29\) in the final estimate we retain a fraction \(2/31\) of the passing weights. The earlier successes counted in Section~\ref{sec:charges} make this deduction possible even when a negative column is charged in all three roles.

\subsection{A signed row identity}
From now on an unbarred quantity refers to the chosen sign. Write \(m_i'=p_i+\bar p_i\) for the number of members of second pairs in row \(i\) that came from first pairs. Let \(n_i\) count second pairs for which both members did so, and \(\Nrr=\sum_i n_i\). With \(\alpha=2/31\), define a two-point average \(\EE_i b=\rho_i b+(1-\rho_i)\bar b\), where
\[
 \rho_i=\begin{cases}
 93/155,&z_i\ge0,\\
 72/155,&z_i<0 .
 \end{cases}
 \qquad
 31(1-\rho_i)z_i=\frac{29}{2}z_i-\frac{21}{10}|z_i| .
\]
This comparison is made after the actual sign is fixed. It introduces no random choice. In particular the second branch retains the sign of a negative \(z_i\).

Define the following two remainders for each row.
\[
 u_i=\EE_i Y_i-H_i-\alpha Y_i,\qquad
 v_i=\frac{3m_i'-n_i}{5}-\EE_i p_i .
\]
Both are nonnegative. For \(u_i\), each request of weight \(h\) has passing value \(5h/2\). The first three rows of the table give its contribution divided by this passing value. For \(v_i\), the other rows give the contribution per second pair. The scale is \(155\).
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Case & \(z_i\ge0\) & \(z_i<0\)\\
\midrule
Request passes for the chosen sign alone &21&0\\
Request passes for the opposite sign alone &0&21\\
Request passes for both signs &83&83\\
One member from a first pair, positive on the chosen sign &0&21\\
One member from a first pair, positive on the opposite sign &31&10\\
Zero or two members from first pairs &0&0\\
\bottomrule
\end{tabular}
\end{center}
For example, the first coefficient is \(\rho_i-2/5-\alpha\), and a request passing on both signs contributes \(1-2/5-\alpha\). A pair with two members from first pairs contributes one to \(p_i\) under either sign. Expanding the score difference gives
\begin{align}
 &(1-\rho_i)(\Sc_i-\overline{\Sc}_i)+u_i+v_i \notag\\
 &\quad=\frac{29}{2}z_i-\frac{21}{10}|z_i|
 +\frac{3m_i'-n_i}{5}-p_i+\frac{29}{31}Y_i-H_i . \label{eq:row}
\end{align}
\newpage

\subsection{Summation on one path}
Let \(J_0=R+U+4T+2L+V+Z\). The total initial weight is \(J=J_0+6R/5\). At each request the change in weight is its passing value, or zero on failure, minus its current weight. Telescoping and counting pair memberships give
\[
 \sum_i(Y_i-H_i)=\Ld+\Lr-J,\quad
 \sum_i m_i'=2R-D_R,\quad \sum_i p_i=P_R .
\]
Define
\[
 \eps_1=\sum_i(1-\rho_i)(\Sc_i-\overline{\Sc}_i)-\frac{69}{10}X,
 \qquad \eps_2=\sum_i u_i,\qquad \eps_3=\sum_i v_i .
\]
Every gap is nonnegative. Each of the \(X\) rows from Lemma~\ref{lem:endpoint} contributes at least \((2/5)(69/4)=69/10\). Thus all three remainders are nonnegative. Sum \eqref{eq:row} and substitute \(2g=M+\sum_i z_i+2B+2F\). The \(6R/5\) terms cancel, giving
\begin{align}
 29g={}&\tfrac{29}{2}M+29(B+F)+\tfrac{21}{10}\Delta
       +P_R+J_0+\tfrac35 D_R+\tfrac15\Nrr \notag\\
       &-\Ld-\Lr+\tfrac{2}{31}Y+\tfrac{69}{10}X
       +\eps_1+\eps_2+\eps_3 .\label{eq:combined}
\end{align}
The following five remainders are nonnegative by \eqref{eq:marks}, the size of a \(T\) test, \eqref{eq:direct}, \eqref{eq:capacity} and the count of earlier successful requests, respectively.
\begin{align*}
 \eps_4&=R+2M+B+F+T+L+Z+X-|\Oset|,\\
 \eps_5&=2T-c_T,\qquad
 \eps_6=\tfrac85\Delta+5M+\tfrac35D_R-\Ld,\\
 \eps_7&=\tfrac{29}{31}(C_r-\Lr),\qquad
 \eps_8=\tfrac{2}{31}(Y-\Lr-11\Hs).
\end{align*}
Using \eqref{eq:partition} to eliminate \(|\Oset|\) yields
\begin{align*}
 P_R+J_0&=\tfrac d2-\tfrac\Delta2-\tfrac52M-B-F-X+T+\eps_4+\eps_5,\\
 -\Lr+\tfrac{2}{31}Y&=-\tfrac{29}{31}C_r+\tfrac{22}{31}\Hs+\eps_7+\eps_8 .
\end{align*}
The coefficient of \(\Delta\) in \eqref{eq:combined} becomes \(21/10-1/2-8/5=0\). Substituting \(C_r\) and using \(29g-d/2=29w-73d\) gives the exact identity
\begin{align}
 29w-73d={}&7M+\tfrac{288}{31}F+\tfrac15\Nrr
          +\tfrac{137}{124}(B-\Hs)+\tfrac{20}{31}\Hs \notag\\
          &+T+\tfrac{59}{10}X+\sum_{j=1}^{8}\eps_j . \label{eq:certificate}
\end{align}
For example, the coefficients for a negative column with a third entry, first below full charges and then at full charges, are
\[
 28-\frac{29}{31}\left(30-\frac54\right)=\frac{137}{124},\qquad
 28-\frac{29}{31}\cdot30+\frac{22}{31}=\frac{20}{31}.
\]
All terms are nonnegative for every permitted assignment of charges. Since this is one legal path, \(W\ge w\ge\ceil{73d/29}\). This proves Theorem~\ref{thm:main}.\hfill\qedsymbol
\newpage

\section{A converse for local elimination}\label{sec:local}
The next bound depends on the structure of the algorithm. It allows the selected row to involve coordinates from outside the two triples under consideration.

\begin{definition}\label{def:local}
A local triple elimination strategy first reads the first \(3k\) unit rows and orients them by sign. On midpoint transcripts it partitions these rows into triples and makes \(k-1\) merges. Before each merge it chooses two active triples and queries one arbitrary linear row. For either midpoint reply it retains one of the two original triples and leaves all other active triples unchanged. For \emph{every} input compatible with the prefix including that reply, the retained triple is zero exactly when both triples are zero. Pair selection can be adaptive. The final continuation is unrestricted.
\end{definition}
\begin{proposition}\label{prop:local}
Every correct strategy of Definition~\ref{def:local} with \(d=3k+2\ge5\) and \(t=4k+3\) satisfies \(W\ge3d-2\).
\end{proposition}
\begin{proof}
Fix a midpoint prefix. Each active triple represents a cluster. Maintain a family of compatible assignments by giving every original triple in a cluster the same oriented three bits in corresponding positions. Clusters choose their words independently, and the last two coordinates are arbitrary. This holds just after the unit queries.

Restrict a merge row to this family, summing signed coefficients for corresponding positions within each cluster. The two signs cannot both keep the same side. Otherwise, setting only the discarded side nonzero, all its nonempty subset sums must avoid \(0,\pm1\). Each singleton would be \(\pm2\), but any two of these sum to \(0\) or \(\pm1\).

Label the sides so that plus keeps the left. With just the left side nonzero every nonempty subset sum must avoid \(0,-1\), hence belongs to \(\{1,2,3\}\). If one coefficient is \(3\), each other coefficient must be \(3\), but the triple sums to \(4\) modulo five. Without \(3\), a \(2\) forces the other two to be \(1,1\), again giving \(4\). Thus all three are \(1\). By symmetry the right coefficients are all \(-1\). These six effective coefficients come from disjoint sets of original coordinates, so the row costs at least six.

Fix the other clusters and last two coordinates, with contribution \(b\). Setting the right side zero and the left nonzero gives \(b+\{1,2,3\}\subseteq\{1,2,3\}\), forcing \(b=0\). Equal words on both sides therefore give value zero and admit both signs. This proves the invariant after merging.

Fix the prefix through all merges. To form a five-dimensional test, first query three unit rows with the decoder of Section~\ref{sec:decoder}. On continuation copy their oriented values into each original triple, undoing its fixed unit signs, and pass through the last two coordinates. This defines a known linear embedding on that branch, determined by the three new signs. Its image on continuing inputs is compatible with the fixed original midpoint prefix, even if the three new replies were not midpoints. Each suffix query uses the pulled-back row, computable from the signs alone. The support cannot increase, and the embedded input is zero exactly at zero. The resulting test uses at most seven queries, hence exactly seven in the worst case by Theorem~\ref{thm:depth}. Theorem~\ref{thm:main} in dimension five forces total cost at least \(13\), so some original suffix costs at least \(10\). Adding the prefix gives \(3k+6(k-1)+10=3d-2\).
\end{proof}
\newpage

\section{Finite certificates}\label{sec:checks}
The proofs above cover all stated dimensions. The computations below check the implementation and finite identities used in those proofs. The supplement gives two exact transcripts and selected examples. The programs and underlying data files are not included.

\subsection{Two counts before the last query}
For fixed unit signs count assignments of oriented bits together with comparison signs, classified by the surviving weight \(j\). A leaf contributes \((1,3,3,1)\). Combining child counts \(A,B\) gives
\[
 C_j=2A_j B_j+A_{j-1}B_j+A_jB_{j-1},\qquad 0\le j\le3,
\]
with negative indices zero. Equal weights admit two signs and a difference of one admits one. An unpaired child advances unchanged. At the root, for fixed \(\tau,a,b\), the last coordinate is in bijection with the value of \(v\). The numbers of admissible choices of \(u,v,\eta\) at weights \(0,1,2,3\) are \(4,1,1,4\), respectively. Including the \(d-1\) unit signs and \(\tau\) gives \(2^d(4C_0+C_1+C_2+4C_3)\) compatible pairs of an input and a sign prefix through \(S\).

A second calculation expands every original row for each prefix. The unit signs restrict the first \(d-1\) coordinates to two choices each, leaving \(5\cdot2^{d-1}\) candidates. Intersecting the row constraints gives the same counts. For each prefix, the union of the two continuation sets at the last query is exactly \(\{0\}\).
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(d\)& \(t\)& Prefixes & Compatible pairs & Min--max per prefix & \(W\)\\
\midrule
5&7&64&448&7&14\\
8&11&1,024&25,600&19--31&23\\
11&15&16,384&1,822,720&64--157&32\\
14&19&262,144&137,887,744&247--805&41\\
\bottomrule
\end{tabular}
\end{center}
An independent traversal from all \(5^5\) and \(5^8\) fixed inputs checks every legal continuation sign and early rejection. It encounters \(11{,}977\) and \(1{,}842{,}405\) pairs of an input and a query node, respectively.

\subsection{Checks of the lower bound}
The local witness calculation checks \(1{,}098\) matrices, including identifications of row indices. A separate rational calculation verifies both signed row identities and the coefficients in the final sum on a basis of \(21\) formal variables. The online implementation recomputes the two scores before each choice and verifies \eqref{eq:certificate} using exact arithmetic. One test has \(a_i=2\), \(\bar a_i=3\) and scores \(2065/20\) and \(1820/20\). It exercises the negative branch of the signed identity. A separate implementation checks the comparison tree for \(1\le k\le128\), matching both scores on all \(33{,}408\) queried rows. These are path checks. The tree-wide cost follows from Section~\ref{sec:tree}.
\newpage

\section{Scope and disclosures}\label{sec:scope}
In the dimensions \(d=3k+2\ge5\), the construction excludes a uniform lower bound \((3+\delta)d\) for any fixed \(\delta>0\) and all sufficiently large \(k\). Proposition~\ref{prop:local} leaves room to save at most one further occurrence within Definition~\ref{def:local}. General trees can change their representation or defer the decision about a pair of groups. The lower bound for those trees is \eqref{eq:main}. We leave open whether \(\Wopt(3k+2)/(3k+2)\) converges and whether the ratio can stay below \(3\) by a fixed amount along an unbounded sequence.

\notes{AI use and author review.}
ChatGPT and Codex drafted most of the text, helped develop and check the arguments, wrote and ran verification programs, checked references and reviewed the typeset pages. Rui Hao reviewed the overview and the statements of the results but has not checked the proofs in full. The separate AI-assisted mathematical and computational checks do not constitute human peer review. No claim of priority or external assessment is made.

\notes{Rights.}
{\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000\rightsnotice\ No representation is made about the legal effect of this notice.\par}

\renewcommand{\refname}{References}
\end{document}


\head{S1\quad Integer representatives of a fixed input}
\noindent Supplement to \emph{Adaptive Zero Testing over Finite Fields with Bounded Phase Error and Sparse Queries}. Rui Hao. 27 December 2026.

\notes{An explicit presentation.}
Take \(d=11\) and let \(\mathbf 1\) be the column of \(d\) ones. Use the following integer matrices to present the same space in \(d+1\) generators.
\[
 \mathsf A=\begin{pmatrix}5I_d&-\mathbf 1\\0&1\end{pmatrix},
 \qquad H=\begin{pmatrix}I_d&\mathbf 1\end{pmatrix},
 \qquad H\mathsf A=\begin{pmatrix}5I_d&0\end{pmatrix}.
\]
The map \(b\mapsto Hb\bmod5\) is onto \(\F^d\). It kills every column of \(\mathsf A\). Conversely, if \(Hb\equiv0\pmod5\), the integer vector with last entry \(b_{d+1}\) and entries \((b_i+b_{d+1})/5\) for \(i\le d\) maps to \(b\) under \(\mathsf A\). This proves \(\Z^{d+1}/\mathsf A\Z^{d+1}\simeq\F^d\).

\notes{Lifting the row.}
Represent each coefficient of the original row \(\ell\) in \(\{0,\pm1,\pm2\}\). An integer lift is
\[
 \lambda=\ell H=\Big(\ell_1,\ldots,\ell_d,\sum_{i=1}^d\ell_i\Big),
 \qquad \lambda\mathsf A=(5\ell,0).
\]
Take \(b=(x,0)\) for the two inputs of Section S2, using the same integer representatives for \(x\). Set \(s_i=(-1)^i i\) for \(1\le i\le d\), set \(s_{d+1}=-3\), and take \(b'=b+\mathsf A s\). The exponent coefficient changes by an integer,
\[
 \lambda b'/5-\lambda b/5=\sum_{i=1}^{d}\ell_i s_i.
\]
Adding any row in \(5\Z^{d+1}\) to \(\lambda\) also preserves the return. Each target is fixed before the first query and is kept throughout the execution.

\notes{Last query.}
On the input \(x=e_9\), the last row is \(2e_9-2e_{10}+2e_{11}\) in functional notation. Its lift has final coefficient \(2\). The two exponent coefficients are \(2/5\) and \(-298/5\), which differ by \(-60\). The observation \(11/40\) therefore has circular error \(-1/8\) in both executions.

\notes{Computational records.}
The program \file{integer\_lift.py} generated \(60\) records in \file{integer\_lift.tsv} using exact arithmetic. They include targets, rows, lifts, products with \(\mathsf A\), unreduced exponents, residues, observations, signed circular errors and support costs. All executions use the mathematical model. No physical measurements were made. The programs and data files named in this supplement are not included.
\vfill
\noindent{\color{mute}\rule{\linewidth}{.4pt}}\par
\smallskip
\noindent{\footnotesize\raggedright\hyphenpenalty=10000\exhyphenpenalty=10000\textbf{Rights notice.} \rightsnotice\par}
\newpage
\head{S2\quad Two executions through the last row}
\noindent Let \(e_i\) denote the \(i\)-th unit vector or its coordinate functional, according to context. The two inputs are \(0\) and \(e_9\) in dimension \(11\). Write \(P=e_1+e_2+e_3\), \(Q=e_4+e_5+e_6\) and \(D=e_7+e_8+e_9\). The two comparisons keep the first and then the third triple. The rows below are in the original coordinates.

The observation on zero is \(y_0\). For the second input the true residue is \(j\), the observation is \(y_9\) and the signed circular error is \(\delta_9\), the representative of \(y_9-j/5\) in \([-1/2,1/2)\). On the zero input the error equals \(y_0\). The last two columns give row width and cumulative support on either execution.
\begin{center}
\small
\renewcommand{\arraystretch}{1.29}
\begin{tabular}{@{}rlrrrrrr@{}}
\toprule
Step&Row&\(y_0\)&\(j\)&\(y_9\)&\(\delta_9\)&Width&Cost\\
\midrule
1&\(e_1\)&\(1/10\)&0&\(1/10\)&\(1/10\)&1&1\\
2&\(e_2\)&\(1/10\)&0&\(1/10\)&\(1/10\)&1&2\\
3&\(e_3\)&\(1/10\)&0&\(1/10\)&\(1/10\)&1&3\\
4&\(e_4\)&\(1/10\)&0&\(1/10\)&\(1/10\)&1&4\\
5&\(e_5\)&\(1/10\)&0&\(1/10\)&\(1/10\)&1&5\\
6&\(e_6\)&\(1/10\)&0&\(1/10\)&\(1/10\)&1&6\\
7&\(e_7\)&\(1/10\)&0&\(1/10\)&\(1/10\)&1&7\\
8&\(e_8\)&\(1/10\)&0&\(1/10\)&\(1/10\)&1&8\\
9&\(e_9\)&\(1/10\)&1&\(1/10\)&\(-1/10\)&1&9\\
\midrule
10&\(P-Q\)&\(1/10\)&0&\(1/10\)&\(1/10\)&6&15\\
11&\(P-D\)&\(-1/10\)&\(-1\)&\(-1/10\)&\(1/10\)&6&21\\
\midrule
12&\(e_{10}\)&\(1/10\)&0&\(1/10\)&\(1/10\)&1&22\\
13&\(e_{11}+e_7-e_8\)&\(1/10\)&0&\(1/10\)&\(1/10\)&3&25\\
14&\(2e_7+e_9+e_{10}+e_{11}\)&\(1/10\)&1&\(1/10\)&\(-1/10\)&4&29\\
15&\(2e_9-2e_{10}+2e_{11}\)&\(1/10\)&2&\(11/40\)&\(-1/8\)&3&32\\
\bottomrule
\end{tabular}
\end{center}
The first fourteen observations agree. A deterministic controller therefore selects the same last row in both executions. On the nonzero input the final observation exceeds \(1/5\) in absolute value. The rejection costs three additional occurrences, so both paths have depth \(15\) and cost \(32\).

\notes{Computational checks.}
The controller in \file{tournament.py} produced the table \file{twin.tsv}. The checks included regenerating the table with \file{counts.py}, replaying both sequences with a separate implementation in \file{audit05.py}, and verifying the integer lifts in Section S1. Each controller received only the observation or its decoded sign.
\newpage
\head{S3\quad Two checks on the support inequality}
\noindent The following examples test the bookkeeping on individual paths. The general inequality follows from Sections 5--8 of the manuscript. All column and row numbers on this page start at one.

\notes{Three charges forced onto one column.}
The path in \file{positive\_23.tsv} has \(31\) queries and support \(66\). All selected midpoint signs are positive, so the zero vector realizes the entire path. Column \(5\) has entries \(1,-1,-1\) in rows \(7,13,15\). The first two entries agree with the hypothetical edge \(E_{7,13}\). Its third entry supplies the extra occurrence.

For the three successful tests below, each listed positive column has exactly three entries. Each negative column other than \(5\) in the lists has exactly two. Thus only column \(5\) can pay. The values in the last column have been multiplied by \(20\), as in \file{payments\_23.tsv}.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}crcccr@{}}
\toprule
Type&Positive&Direct&Partner&Auxiliary&Charge times \(20\)\\
\midrule
\(R\)&6&5&9&--&275\\
\(R\)&7&8&5&--&275\\
\(U\)&14&--&8&5&50\\
\bottomrule
\end{tabular}
\end{center}
The \(R\) requests succeed in rows \(15,18\) for the first test and \(16,19\) for the second. The two first successes each contribute \(11/2\) to the sum of passing weights. Row \(20\) supplies the \(U\) success. The three terminal weights and the two earlier weights total
\[
 (275+275+50)/20=30,\qquad (110+110)/20=11,
\]
respectively. At \(d=50\), columns \(5\) and \(20\) each carry one such set of three charges. The recorded path has length \(67\) and cost \(144\). Neither path cost is asserted to be the maximum over its tree.

\notes{A chosen sign with fewer positive second entries.}
In case \file{minority} of \file{boundary.tsv}, row \(15\) at \(d=20\) has \(a_i=2\), \(\bar a_i=3\), \(p_i=0\) and \(\bar p_i=2\). Three earlier \(R\) tests request the chosen sign. Their current weights are \(11/2\) each, giving the scores
\[
 20\mathcal S_i=620\cdot2+3\cdot275=2065,\qquad
 20\overline{\mathcal S}_i=620\cdot3-20\cdot2=1820.
\]
Here \(z_i=-1\), so \(\rho_i=72/155\). The signed term is \(31(1-\rho_i)z_i=-83/5\). Replacing \(z_i\) by \(|z_i|\) in that term would reverse its sign.

\notes{Checking the examples.}
The program \file{cross\_checks.py} reconstructed both scores, all permissible charges and the endpoint cases from the stored rows. Two programs also recomputed the eight nonnegative remainders on the completed paths.

\notes{AI use.}
ChatGPT and Codex assisted with the mathematics and verification programs. AI generated most of the text. These checks do not constitute external peer review.